\documentclass[aps,prl,10pt,reprint,twocolumn,superscriptaddress]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx,adjustbox}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Local States, Point Contact, and the Initial Information for Transport in the Lieb-Liniger Gas},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Herm}{Herm}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ReOp}{Re}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\begin{document}

\title{Local States, Point Contact, and the Initial Information for Transport in the Lieb--Liniger Gas}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
In the repulsive Lieb--Liniger gas, can all Euler-scale currents be right while the local quantum state is wrong? We construct such preparations at positive temperature and finite repulsion. For exact Gibbs logarithms refined sufficiently slowly, two initial tests decide the two predictions. A positive variance of neighboring rapidity samples tests the full interval state, whereas a signed contraction of density and current differences tests the family of spatially tested marked currents. The latter can vanish by cancellation even at nonzero variance. We also construct finite-ring states agreeing exactly in position statistics, Bethe probabilities, and every reduction omitting one of a growing number of control regions. Their stress and energy flux differ at a prescribed time; one directional charge probability determines the discrepancy within this family. For a fixed smooth logarithm, including a scalar potential release or noncommuting spectral drive, we prove convergence in energy-weighted trace norm on prescribed intervals, convergence of the point contact, and convergence of the spatially tested uncut energy current, uniformly on compact Euler scales.
\end{abstract}

\maketitle

\section{Introduction and Physical Setting}
\label{sec:intro}

In generalized hydrodynamics (GHD) for one-dimensional integrable quantum gases, a locally equilibrated initial state is expected to determine both the Euler-scale evolution of the root density and the local microscopic state and conserved currents at later times~\cite{DoyonHuebner2023,HuebnerDoyon2024a,HuebnerDoyon2024b}. At positive temperature and finite repulsive coupling, however, the initial data that suffice to fix the macroscopic rapidity trajectory do not automatically fix the momentum or energy flux at a prescribed time, nor do the data that fix every flux automatically determine the local reduced density matrix. The obstruction is neither a zero-temperature singularity nor a high-momentum tail: it arises from correlated relative displacements across rapidities---which we term \emph{registration}---between fine structures that are spatially separated at preparation and coincide at a later event.

We work on the bosonic Fock space $\mathcal{F}(\mathbb{T}_R)$ over a circle $\mathbb{T}_R$ of length $R$ in units $\hbar = 2m = 1$. In the $N$-particle sector, the repulsive Lieb--Liniger Hamiltonian
\begin{equation}
  H_N = -\sum_{i=1}^N \partial_i^2
        + 2c\sum_{1\le i<j\le N}\delta(x_i-x_j),
  \qquad 0<c<\infty,
  \label{eq:Hamiltonian}
\end{equation}
is defined via its closed repulsive contact quadratic form on the symmetric Sobolev space~\cite{YangYang1969,Dorlas1993,Emsiz2010,Wen2026Release}. Given an initial state $\Gamma_0$, its unitary evolution is $\gamma_t = e^{-itH}\Gamma_0 e^{itH}$, and Euler space-time coordinates are $X = x/\ell$ and $\tau = t/\ell$. We consider two thermodynamic-Euler limit orders: the joint limit $\ell\to\infty$, $R/\ell\to\infty$, and the thermodynamic-first limit in which $R\to\infty$ is taken first at fixed $(\ell,t)$, followed by $\ell\to\infty$. In general sequence statements, any fixed-scale inner limit is assumed to exist for the reading under consideration.

Two types of observables probe the evolving gas. A macroscopic spatial reading of a density or current $B$ against a real probe $f\in C_c^\infty(\mathbb{R})$ (explicitly allowing $\int f(X)\,dX\neq 0$) is
\begin{equation}
  B_\ell(f,\tau) = \ell^{-1}\Tr\!\big(\gamma_{\ell\tau} B[f_\ell]\big),
  \qquad f_\ell(x)=f(x/\ell).
  \label{eq:spatial-reading}
\end{equation}
A microscopic interval reading restricts $\gamma_{\ell\tau}$ to a translated bounded interval $\ell X+J$ and translates the resulting reduced density matrix back to the fixed interval $J$, producing $\gamma_{\ell,X,\tau}^J$. Writing $H_J^{\mathrm{Neu}}$ for the interacting Neumann Hamiltonian on $J$ (retaining the repulsive contact form) and $C_J = (1+H_J^{\mathrm{Neu}})^{1/2}$, we measure microscopic accuracy by the energy-weighted trace norm
\begin{equation}
  \|\delta\|_{1,J} = \|C_J \delta C_J\|_1,
  \label{eq:weighted-norm}
\end{equation}
which dominates both the ordinary trace norm and the local energy discrepancy.

The reference equilibrium is the grand-canonical thermal state $\sigma_R = Z_R^{-1}e^{-\beta(H-\nu N)}$ with $\beta>0$, $\nu\in\mathbb{R}$, and relative entropy $D_R(\Gamma)=D(\Gamma\Vert\sigma_R) = \Tr[\Gamma(\log\Gamma-\log\sigma_R)]$. Spectral observables are constructed from the short-arc Bethe multipliers $B_i(e^{-is\,\cdot})$ acting on coordinate $i$ with spectator coordinates retained and ring cutoff $|s|<R/40$~\cite{Wen2026Currents,TracyWidom2008}, relying on the simultaneous volume and coincidence-face estimates of Ref.~\cite{Wen2026Release} (Sec.~2, Eqs.~(2.1)--(2.4)). For a real Fourier mark $b(k)=\int e^{-isk}\,d\mu_b(s)$ with finite first absolute range moment $\int(1+|s|)\,d|\mu_b|(s)<\infty$, the charge $q_{b_R}[f_\ell]$ and its physical current $\mathcal{J}_{b_R}[f_\ell]$ are defined in the continuum gauges of Ref.~\cite{Wen2026Currents} (Supp.~T1 and T6); the sines and cosines alone separate finite rapidity measures. For the physical stress $\Pi$ (Ref.~\cite{Wen2026Currents}, Supp.~T6.8), the exact local stress includes an improvement term $-\partial_x^2 n/2$ that vanishes in spatial tests at Euler scale. The continuous pair-face density (point contact) is $\mathcal{C}(x)=\psi^{\dagger 2}\psi^2(x)$, and $\mathcal{J}_h[f_\ell]$ denotes the uncut microscopic energy current in the continuum energy gauge of Ref.~\cite{Wen2026Currents} (Supp.~T6.11), where the higher-charge collision structure~\cite{BorsiPozsgayPristyak2019,DaviesKorepin2011} requires fourth-order spectral control.

Let $K(d)=2c/(c^2+d^2)$ be the Lieb--Liniger scattering kernel and $\mathcal{T}a = K*a/(2\pi)$, with convolution always in rapidity. For a filling $\vartheta(k)\in[0,1]$, the thermodynamic Bethe ansatz (TBA) maps $r=r[\vartheta]$ and $j=j[\vartheta]$ are defined by~\cite{YangYang1969,MosselCaux2012}
\begin{align}
  A &= 1 + K*r, & V &= 2k + K*j, \nonumber\\
  r &= \frac{\vartheta A}{2\pi}, & j &= \frac{\vartheta V}{2\pi},
  \qquad v = \frac{V}{A}, \qquad g_r = \frac{A}{2\pi}.
  \label{eq:TBA-map}
\end{align}
Equivalently, with dressing $a^{\mathrm{dr}} = a + \mathcal{T}(\vartheta a^{\mathrm{dr}})$, one has $A = 1^{\mathrm{dr}}$ and $v = (2k)^{\mathrm{dr}}/1^{\mathrm{dr}}$. Given an initial filling $\theta_0(X,k)$, the Euler trajectory $(\theta,\rho,j_*)$ solves the GHD equation~\cite{DoyonHuebner2023,HuebnerDoyon2024a,HuebnerDoyon2024b}
\begin{equation}
  \partial_\tau \rho + \partial_X j_* = 0,
  \qquad \rho = r[\theta],
  \qquad j_* = j[\theta] = \rho v^{\mathrm{eff}},
  \label{eq:GHD}
\end{equation}
with effective velocity $v^{\mathrm{eff}}=v[\theta]$ and predicted energy density, stress, and contact
\begin{equation}
  e_* = \int k^2\rho\,dk, \qquad
  \Pi_* = \int k j_*\,dk, \qquad
  \mathcal{C}_* = \frac{2e_* - \Pi_*}{c}.
  \label{eq:macro-readings}
\end{equation}
For each admissible filling $\vartheta$, $\omega_\vartheta^J$ denotes the homogeneous consistent family of interval density matrices constructed from real-root overlaps and spatial splitting in Ref.~\cite{Wen2026Currents} (Supp.~I1--I7; cf.~\cite{CalabreseLeDoussal2014,Fuksa2016,Pozsgay2010,GoldsteinAndrei2015,BastianelloPiroliCalabrese2018}), extended in the Supplemental Material~\cite{SM} (Sec.~R2) to canonical states under a common second-moment envelope including empty or filled bands.

\emph{Earlier results.}---For scalar release, Ref.~\cite{Wen2026Release} (Theorem~1) derived the three microscopic density readings. For smooth spectral drives, Ref.~\cite{Wen2026Currents} (Theorem~1) gave fixed-time currents and spatial means of weighted interval distances under $o(\ell)$ relative-entropy perturbations. Its Theorem~2 reached prescribed centers in ordinary trace norm and the uncut energy flux for exact inverse drives with compact excess filling. Its Theorems~3 and 4 distinguished the deterministic weak trajectory from an instantaneous stress measurement.

\begin{table*}[t]
  \caption{Which observations follow from the preparation? Spatial tests of currents use fixed smooth probes. The two registration tests apply to slow refinements at a specified time; the cubic flux then requires a common third-moment envelope.}
  \label{tab:overview}
  \begin{ruledtabular}
  \begin{tabular}{@{}p{.305\textwidth}@{\hspace{9pt}}p{.31\textwidth}@{\hspace{9pt}}p{.32\textwidth}@{}}
    Preparation & Currents & Local observations \\\hline
    Linear cost, deterministic entrance, envelope (Proposition~\ref{prop:linear}) & Marked currents and stress in space-time distributions & Contact in distributions; tested energy in time $L^1$ \\[3pt]
    Also entropy saturation at a regular target~\cite{Wen2026Currents} & Fixed-time marked currents and stress & Spatial mean of weighted interval errors vanishes \\[3pt]
    Exact, fixed smooth logarithm (Theorem~\ref{thm:local}) & Includes the uncut energy flux & Weighted intervals at prescribed centers and continuous point contact \\[3pt]
    Signed test~\eqref{eq:signed-test} (Theorem~\ref{thm:flux}) & Equivalent to agreement for all marked currents & Smeared contact agrees; an interval observable can disagree \\[3pt]
    Positive test~\eqref{eq:pos-test} (Theorem~\ref{thm:interval}) & Implies the signed test & Equivalent to spatial-mean recovery of weighted interval states \\
  \end{tabular}
  \end{ruledtabular}

\end{table*}

Here we go beyond compact filling changes, identify separate initial tests for local states and fluxes, and quantify which finite-ring data can agree despite a later flux difference (Table~\ref{tab:overview}).

\section{Energy and Stress at Linear Entropy Cost}
\label{sec:linear}

First assume a deterministic entrance with linear thermal cost and a common rapidity envelope satisfying
\begin{equation}
\begin{gathered}
0\le\theta_0(X,k)\le F(k)\le1,\quad\kappa=\|\mathcal T F\|_\infty<1,\\
\int(1+k^2)F(k)\,dk<\infty.
\end{gathered}
  \label{eq:envelope}
\end{equation}
Under~\eqref{eq:envelope}, $1\le A \le (1-\kappa)^{-1}$, and solving for $V-2k$ in~\eqref{eq:TBA-map} is governed by the same $\kappa$-contraction. Suppose $D_R(\Gamma_0) = O(\ell)$ and that the initial marked densities concentrate deterministically at $\rho_0 = r[\theta_0]$ as in Ref.~\cite{Wen2026Currents} (Supp.~T3.4). In particular, this concentration follows from weak spatial convergence of all bounded interval measurements to the canonical interval field (including measurable fillings with empty or filled bands~\cite{SM}, Sec.~R2):
\begin{equation}
  \int f(X)\Tr\!\big(\gamma_{\ell,X,0}^J B\big)\,dX
  \longrightarrow
  \int f(X)\omega_{\theta_0(X)}^J(B)\,dX
  \label{eq:init-weak}
\end{equation}
for every fixed bounded interval $J$, $B\in\mathcal{B}(\mathcal{F}(J))$, and $f\in C_c^\infty(\mathbb{R})$.

As established in Ref.~\cite{Wen2026Currents} (Theorem~3, Supp.~T4.4--T4.7), the quantum step avoids assuming local equilibrium on future time slices: one transports spatially ordered marked observables jointly before taking products of expectations. Inserting a compensated rapidity shift introduces the normal coordinate $Y = X + K*\int(\mathbf{1}_{Z<X}-r_0(Z))\rho(Z)\,dZ$ with a smooth reference step $r_0$~\cite{Wen2026Release,DoyonHuebner2023}. Because the zeroth and first moments in $Y$ share the same physical current, including its collision contribution, subtracting $Y$ times the continuity equation for $\rho$ from that for $Y\rho$ cancels the reference step and forces $(1+K*\rho)j - \rho K*j = 2k\rho$ along every sample path lifted via Ambrosio--Trevisan~\cite{AmbrosioTrevisan2014} (Theorem~7.1, Eqs.~(7.2)--(7.3)). The normal-coordinate contraction then selects the unique deterministic trajectory solving~\eqref{eq:GHD}. Consequently, the weak root law, particle density $n$, momentum density $p$, and particle current $j_n$ converge at every Euler time (uniformly on compact times in tested densities), while the currents of finite-range-moment marks converge in space-time distributions.

The following proposition sharpens the conclusion for the physical energy density $e$, stress $\Pi$, and contact $\mathcal{C}$ without requiring entropy saturation~\cite{SM} (Secs.~R1--R4).

\begin{proposition}[Distributional stress and time-$L^1$ energy]
\label{prop:linear}
Assume $D_R(\Gamma_0)=O(\ell)$, initial marked concentration at $\rho_0 = r[\theta_0]$ (for instance from~\eqref{eq:init-weak}), and the envelope~\eqref{eq:envelope}. Then in the joint limit $\ell,R/\ell\to\infty$, the readings $e_\ell(f,\tau)$, $\Pi_\ell(f,\tau)$, and $\mathcal{C}_\ell(f,\tau)$ converge in space-time distributions to $\int f e_*\,dX$, $\int f\Pi_*\,dX$, and $\int f\mathcal{C}_*\,dX$, respectively. Moreover, for every fixed $f\in C_c^\infty(\mathbb{R})$ and $T<\infty$, the energy error vanishes in absolute time mean:
\begin{equation}
  \int_{-T}^{T} \left|e_\ell(f,\tau)
  - \int f(X)e_*(X,\tau)\,dX\right| d\tau \longrightarrow 0.
  \label{eq:energy-L1}
\end{equation}
\end{proposition}

\emph{Absence of an energy defect.}---Momentum continuity fixes stress up to a spatial constant, which comparison with the thermal pressure on long windows determines. In the limiting space-time state one recovers the momentum mark by truncation. The exact stress is twice the kinetic energy density plus $c$ times the contact, up to the negligible density improvement. Hence the nonnegative kinetic and pair-face losses $\mu_T,\mu_C$ satisfy
\begin{equation}
  2\mu_T + c\mu_C = 0,
  \label{eq:defect-cancellation}
\end{equation}
so both vanish~\cite{SM} (R3). For $f\ge0$, lower semicontinuity of the energy at moving times bounds the negative part of the tested error. Its signed integral tends to zero, proving~\eqref{eq:energy-L1}; general probes are differences of nonnegative ones.

By contrast, adding \emph{entropy saturation}---requiring that the upper limit of $D_R(\Gamma_0)/\ell$ be at most the local TBA binary relative-entropy functional
\begin{equation}
  D_* = \iint g_0(X,k)\,
        D_{\mathrm{Ber}}\big(\theta_0(X,k)\Vert\theta_\nu(k)\big)\,dX\,dk
        < \infty,
  \label{eq:Dstar}
\end{equation}
with $D_{\mathrm{Ber}}(p\Vert q)=p\log(p/q)+(1-p)\log[(1-p)/(1-q)]$ and thermal filling $\theta_\nu$---removes the entropy gap~\cite{Wen2026Currents} (Theorem~3, Supp.~T5--T6). At every time where the inverse drive is regular almost everywhere, saturation yields fixed-time convergence of $e$, $\Pi$, $\mathcal{C}$, all bounded-mark currents, and the spatial-mean weighted trace distance
\begin{equation}
  \int_I \|\gamma_{\ell,X,\tau}^J - \omega_{\theta(X,\tau)}^J\|_{1,J}\,dX
  \longrightarrow 0,
  \label{eq:L1-weighted}
\end{equation}
which, for a fixed smooth drive, persists under $D(\Gamma_0\Vert\Gamma^u_{\ell,R})=o(\ell)$ (notice that the cost scale is $\ell$, even when $R\gg\ell$). When an extensive entropy gap remains above~\eqref{eq:Dstar}, fixed-time stress can fail even while the trajectory and all three densities follow~\eqref{eq:GHD}: in Ref.~\cite{Wen2026Currents} (Theorem~4, Supp.~F1--F7), modulating a terminal root $r_X$ by $s=1+\eta a(X)\cos(X/\epsilon)$ at $T>0$ and transporting backward yields an initial state agreeing in weighted interval trace with the smooth target, yet along the ray $sr_X$ the operator $D_r b(k)=\int K(k-p)r_X(p)[b(k)-b(p)]\,dp$ on $L^2(r_X\,dk)$ gives strictly negative stress curvature
\begin{equation}
  \frac{d^2}{ds^2}\Pi(sr_X)
  = -4\langle k, D_r(1+sD_r)^{-3}k\rangle_r < 0,
  \label{eq:stress-curvature}
\end{equation}
producing a strict stress loss and contact excess at $T$.

\section{Prescribed Intervals, Point Contact, and Uncut Energy Flux for Smooth Logarithms}
\label{sec:fixed}

Consider now an exact fixed smooth Gibbs preparation with an arbitrary-amplitude localized perturbation $u(X,k)$ of the thermal logarithm $w_\nu(k)=\beta(k^2-\nu)$:
\begin{align}
  \Gamma^u_{\ell,R}
  &= (Z^u_{\ell,R})^{-1}\exp\!\big[-\beta(H-\nu N)-Q_{\ell,R}[u]\big],
  \nonumber\\
  Q_{\ell,R}[u]
  &= \Herm\!\int_{|s|<R/40}\sum_i u_s(x_i/\ell)B_i(e^{-is\,\cdot})\,d\zeta(s),
  \label{eq:Gibbs}
\end{align}
where $u(X,k)=\int u_s(X)e^{-isk}\,d\zeta(s)$ is real, smooth in $X$ with common compact spatial support (periodized once it fits in $\mathbb{T}_R$), and satisfies the full moment hierarchy
\begin{equation}
\int (1+|s|)^m\sup_X|\partial_X^j u_s(X)|\,d\zeta(s)<\infty,
  \label{eq:u-moments}
\end{equation}
for every $j,m=0,1,\ldots$, with a positive dominating measure $\zeta$ and conjugate Fourier pairing~\cite{SM} (Sec.~L1). An atom at $s=0$ produces an ordinary external potential release $u=\beta V_{\mathrm{ext}}(X)$ switched off at $t=0$, and one may add any smooth spatially compact spectral drive $r(X,k)$ whose mixed derivatives decay uniformly as $O((1+k^2)^{-1})$.

The class~\eqref{eq:Gibbs}--\eqref{eq:u-moments} is broader than the compact-excess-filling inverse drives treated in Theorem~2 of Ref.~\cite{Wen2026Currents}. Whenever a scalar potential $V_{\mathrm{ext}}(X)$ is nonzero, the initial pseudoenergy $\varepsilon_{\mathrm{true}}(0,X,k)$ solving
\begin{equation}
  \varepsilon = w_\nu + u - \mathcal{T}\log(1+e^{-\varepsilon}),
  \qquad \theta_0 = (1+e^\varepsilon)^{-1},
  \label{eq:init-TBA}
\end{equation}
retains a nonvanishing large-$|k|$ logit shift. In fact, even a nonzero compactly supported rapidity drive $u(X,\cdot)$ cannot yield compact excess filling $\theta_0(X,\cdot)-\theta_\nu$ at the same position: in the inverse-drive identity $u = \log(\theta_0^{-1}-1) - \log(\theta_\nu^{-1}-1) + \mathcal{T}\log[(1-\theta_0)/(1-\theta_\nu)]$ (Ref.~\cite{Wen2026Currents}, Supp.~T5.4), the convolution of the compact log difference with $K$ would vanish on a half-line, hence everywhere by real analyticity of $K*h$, forcing the difference to vanish because $\widehat{K}(s)=2\pi e^{-c|s|}>0$~\cite{SM} (Sec.~L1).

\begin{theorem}[Prescribed weighted intervals, point contact, and uncut energy flux]
\label{thm:local}
Let $\Gamma^u_{\ell,R}$ be given by~\eqref{eq:Gibbs}--\eqref{eq:u-moments}, and let $(\theta,\rho,v^{\mathrm{eff}})$ be the GHD solution~\eqref{eq:GHD} from~\eqref{eq:init-TBA}. For every finite $T>0$, compact Euler set $I\subset\mathbb{R}$, and fixed bounded microscopic interval $J$,
\begin{align}
  \sup_{|\tau|\le T,\, X\in I}
  \big\|\gamma_{\ell,X,\tau}^J - \omega_{\theta(X,\tau)}^J\big\|_{1,J}
  &\longrightarrow 0,
  \label{eq:thm1-interval}\\
  \sup_{|\tau|\le T,\, X\in I}
  \big|\langle\psi^{\dagger 2}\psi^2(\ell X)\rangle_{\ell\tau}
       - \mathcal{C}_*(X,\tau)\big|
  &\longrightarrow 0,
  \label{eq:thm1-contact}
\end{align}
where~\eqref{eq:thm1-contact} uses the continuous representative of the pair-face density. Moreover, for every real $f\in C_c^\infty(\mathbb{R})$ (including $\int f\neq 0$), the uncut physical energy current in the energy gauge of Ref.~\cite{Wen2026Currents} (Supp.~T6.11) satisfies
\begin{equation}
\sup_{|\tau|\le T}\left|(\mathcal J_h)_\ell(f,\tau)-\iint f k^2 j_*\,dX\,dk\right|\to0,
  \label{eq:thm1-energy-flux}
\end{equation}
uniformly for $\|f\|_{C^2}\le 1$ on any fixed compact support. All three limits hold both jointly as $\ell,R/\ell\to\infty$ and in the thermodynamic-first order ($R\to\infty$ at fixed $\ell,t$, then $\ell\to\infty$).
\end{theorem}

A moving relative entropy below the square-root scale controls both short windows and band interference. The two uses require different additional estimates~\cite{SM} (L1--L10).

\subsection{Periodic comparison and sub-square-root entropy rate}
\label{subsec:periodic-entropy}

Because $u(X,k)$ need not produce compact excess filling, arbitrarily fast particles carry a small disturbance across the ring, and when $R/\ell$ grows slowly, fast rays may wind around $\mathbb{T}_R$ repeatedly before time $T$. Rather than truncating the physical state $\Gamma^u_{\ell,R}$ or the measured current $\mathcal{J}_h[f_\ell]$, we truncate only the initial \emph{excess pseudoenergy} of a periodic comparison state~\cite{SM} (Sec.~L1). Set $D_{\mathrm{per}}=R/\ell$, choose $P=C_*\sqrt{\log\ell}$ with $C_*$ sufficiently large, and let $0\le\chi\le 1$ be smooth with $\chi(y)=1$ for $|y|\le 1$ and $\chi(y)=0$ for $|y|\ge 2$. Define the periodic initial comparison pseudoenergy
\begin{equation}
  \varepsilon(0,X,k) = \varepsilon_\nu(k)
  + \chi(k/P)\big(\varepsilon_{\mathrm{true}}(0,X,k)-\varepsilon_\nu(k)\big),
  \label{eq:truncated-eps}
\end{equation}
and let $(r_{\mathrm{per}},\vartheta_{\mathrm{per}},\varepsilon,A_{\mathrm{per}},v_{\mathrm{per}},j_{\mathrm{per}})$ be the unique periodic GHD solution on the lift. Setting $w=\varepsilon-\mathcal{T}\log(1-\vartheta_{\mathrm{per}})$ and $V_\tau = Q_{\ell,R}[w-w_\nu]$, the instantaneous comparison Gibbs state is $\Sigma_\tau = \Gamma^{w-w_\nu}_{\ell,R}$.

Only rapidities $|k|\le 2P$ carry a filling disturbance, so on $|\tau|\le T$ all perturbed symbols are supported in the projection of an interval of length $O_T(1+P)$ (which may cover the whole circle). On bounded $(X,k)$, the periodic solution converges locally uniformly to the true line solution by domination of the convolution tails by $C_T(1+|k|)$ times a Gaussian. Writing $Z(X,\tau,k)$ for the foot on the lift defined by $Y_0(Z,k)=W(X,\tau,k)-2k\tau$ (Ref.~\cite{Wen2026Currents}, Supp.~T4.5), integrating the characteristic equation gives
\begin{equation}
\begin{aligned}
 Z-X+2k\tau &=-\int_0^\tau (K*j_{\rm per})(X,s,k)\,ds\\
 &\quad -\int_X^Z (K*r_{\rm per})(z,0,k)\,dz,
\end{aligned}
  \label{eq:foot}
\end{equation}
with $Z_X = A_{\mathrm{per}}(X,\tau,k)/A_{\mathrm{per}}(Z,0,k)$ and $\tilde a = \varepsilon_X/A_{\mathrm{per}} = \tilde a(Z,0,k)$ solving $\dot{\tilde a} = -v_{\mathrm{per}}\tilde a_X$~\cite{SM} (Sec.~L1). Even after many windings, the integration length in~\eqref{eq:foot} is $O_T(1+|k|)$, and implicit differentiation with $A_{\mathrm{per}}(Z,0,k)\ge 1$ yields $Z-X+2k\tau = O_T(\langle k\rangle^{-1})$ through every fixed order of mixed derivatives, where $\langle k\rangle=(1+k^2)^{1/2}$, without requiring any bound on $P/D_{\mathrm{per}}$. Measuring symbols by the weighted joint Fourier norm $\|\cdot\|_{\mathcal{W}_m}$ (taking spatial suprema on bounded Euler charts inside the range integral with weight $(1+\sum|s_i|)^m$), spatial Fourier expansion of $u_s$ and streaming $s\mapsto s+2\tau\xi$ yield uniformly on $|\tau|\le T$~\cite{SM} (Sec.~L1):
\begin{align}
  \|w-w_\nu\|_{\mathcal{W}_m} + \|\tilde a\|_{\mathcal{W}_m} &\le C_m,
  \nonumber\\
  \|\dot w\|_{\mathcal{W}_m} + \|\dot{\tilde a}\|_{\mathcal{W}_m}
  + \|k\tilde a\|_{\mathcal{W}_m} &\le C_m(1+P).
  \label{eq:W-bounds}
\end{align}

In the evolution of $D(\gamma_{\ell\tau}\Vert\Sigma_\tau)$ an ordered correction cancels the terms linear in density and current errors~\cite{SM} (L2--L5). Use parent cells of length $L=\ell^{4/7}$; when two labels share a parent, subdivide it into $p\asymp\ell^{2/7}$ cells of length $l=L/p$. With $h=L/\ell$, the errors per length are of order $1/L+h^2+h/\sqrt{l}+h/\sqrt p$, up to powers of $1+P$. A bounded coloring of overlapping charts keeps the Gronwall coefficient of order $1+P$, even when the spatial wake grows. This gives
\begin{equation}
  \sup_{|\tau|\le T} D(\gamma_{\ell\tau}\Vert\Sigma_\tau)
  \le C(1+P)^C e^{C_T(1+P)}\ell^{3/7}
  = \ell^{3/7+o(1)}.
  \label{eq:entropy-3-7}
\end{equation}
The estimate uses the relative positions of marked charges under unitary evolution. For comparison with the moving Gibbs method see Ref.~\cite{NachtergaeleYau2002}, Theorem~2.1 and Secs.~3--4.

\subsection{Prescribed weighted intervals and point contact}
\label{subsec:weighted-contact}

The exponent $3/7 < 1/2$ in~\eqref{eq:entropy-3-7} opens a mesoscopic window $S = \ell^{13/28}$ satisfying $\ell^{3/7+o(1)} \ll S \ll \ell^{1/2}$. Fix a moving center $x_0 = \ell X_\ell$ and a fixed interval $B=[a,b]$. Choosing two randomized seams outside $x_0+SB$ at distance between $\delta S$ and $2\delta S$ from its ends, one forms a tapered periodic copy of length $s_0 \asymp S$ whose relative entropy to its midpoint spectral state $\sigma(w_j)$ is $o(s_0)$~\cite{SM} (Sec.~L5). To replace the moving symbol $w_j$ by the fixed regular limit drive $w_\infty$ without needing Fourier-norm convergence through $\tau=0$, the commuting spectral logarithms obey
\begin{align}
  D(\eta_0\Vert\sigma(w_\infty))
  &\le 2D(\eta_0\Vert\sigma(w_j))
       + \log Z(2w_j - w_\infty) \nonumber\\
  &\quad + \log Z(w_\infty) - 2\log Z(w_j),
  \label{eq:commuting-entropy}
\end{align}
whose pressure terms divide by $s_0$ to zero by Gaussian domination. Translation averaging on the circle of length $s_0$ preserves the spectral cost and identifies every local limit with the unique equilibrium maximizer $\omega_{\theta_\infty}$ (Ref.~\cite{Wen2026Currents}, Supp.~T2).

By Pinsker's inequality applied to the translated initial logarithm and commutation of translations $U_z$ with $e^{-itH}$, the actual evolved state satisfies (Ref.~\cite{Wen2026Currents}, Supp.~T8.3;~\cite{SM}, Sec.~L5)
\begin{equation}
  \|\gamma_{\ell\tau} - U_z\gamma_{\ell\tau}U_z^*\|_1
  \le C|z|/\sqrt{\ell},
  \qquad |z|\le\ell.
  \label{eq:pinsker-trans}
\end{equation}
Because $S = o(\sqrt{\ell})$, Eq.~\eqref{eq:pinsker-trans} transfers ordinary trace convergence from the $O(S)$-averaged translates directly to the prescribed center $x_0$. Bounding the Neumann energy on $x_0+SB$ above by the periodic copy and below by spectrally truncated unit tiles gives mesoscopic energy convergence for every bounded $B$:
\begin{equation}
  S^{-1}\langle h[\mathbf{1}_{x_0+SB}]\rangle_{\gamma_{\ell\tau}}
  \longrightarrow |B|e_\infty.
  \label{eq:mesoscopic-energy}
\end{equation}

Ordinary trace convergence and~\eqref{eq:mesoscopic-energy} do not yet yield the energy on a fixed microscopic interval $J$ or the point contact at $\ell X$. To remove the short average, we establish higher translation-derivative bounds for the exact initial exponential~\eqref{eq:Gibbs}~\cite{SM} (Sec.~L7): for every fixed integer $m\ge 1$,
\begin{equation}
  \big\|\partial_z^m(U_z \gamma_{\ell\tau} U_z^*)\big\|_1
  \le C_m \ell^{-m/2}.
  \label{eq:higher-trans}
\end{equation}
Equation~\eqref{eq:higher-trans} is proved before evolution at $z=0$ by expanding the translated exponent $-\beta(H-\nu N)-V_{\mathrm{in}}$ into its degree-$m$ Taylor polynomial $A_m(z)$ on the complex disk $|z|\le\sqrt{\ell}$. There $\ReOp A_m(z)$ differs from the actual exponent at $\ReOp z$ by a marked perturbation of size $O_m(\ell^{-1})$, whose partition-function ratio stays $O_m(1)$. Sectorwise Lie-Trotter products and Schatten--H\"older give $\|\exp(A_m(z))\|_1\le\Tr\exp(\ReOp A_m(z))$, while the Duhamel series provides trace-norm holomorphy and derivative agreement through order $m$. Cauchy's estimate on $|z|=\sqrt{\ell}$ and commutation with $e^{-itH}$ yield~\eqref{eq:higher-trans}.

Next, enclosing the observation interval inside a middle periodic circle of length between $2a$ and $4a$ via direct-sum cut isometries gives the local graph bound~\cite{SM} (Sec.~L7)
\begin{equation}
  F_a = \sup_{|J|=a}\big\langle N_J^4/a^2 + (N_J^2/a)H_J^{\mathrm{Neu}}\big\rangle_{\gamma_{\ell\tau}}
      \le C(a^2+\ell^2),
  \label{eq:local-graph}
\end{equation}
and hence $\sum_\alpha\|(1+H_{\mathrm{mid},\alpha})Y_\alpha\|_2^2\le C(a^2+\ell^2)$ for the split purification components $Y_\alpha$. For the continuous pair-face reading at an interior point $y$, the one-dimensional Sobolev inequality applied to the pair-trace vector controls $\mathcal{C}_y$ by the local energy $e_Z$ and fourth-order form $q_Z$ (summed chamber second derivatives and tangential pair derivatives~\cite{SM}, Sec.~L6):
\begin{equation}
  \mathcal{C}_y[Z] = 2\sum_{i<j}\|Z(\dots,y,y,\dots)\|^2
  \le C\big(e_Z + \sqrt{e_Z q_Z}\big).
  \label{eq:sobolev-contact}
\end{equation}
Compressing either $O=h[\mathbf{1}_J]$ or $O=\mathcal{C}_y$ solely by the middle-circle Hamiltonian projection $P_B=\mathbf{1}_{1+H_{\mathrm{mid}}\le B}$ produces a bounded pullback $O^{(B)}$ with $\|O^{(B)}\|\le C B^{3/2}$ and truncation error
\begin{equation}
  |\langle O - O^{(B)}\rangle_{\gamma_{\ell\tau}}|
  \le C(1+\ell)^2 B^{-1/4}.
  \label{eq:spectral-trunc}
\end{equation}
Setting $B=\ell^{12}$ and applying Taylor's formula with a smooth compactly supported signed kernel $K_m$ of unit mass whose moments of orders $1,\dots,m-1$ vanish, Eqs.~\eqref{eq:higher-trans} and~\eqref{eq:spectral-trunc} give, for every $0\le\alpha<1/2$,
\begin{align}
  &\left|\langle O_{x_0}\rangle_{\gamma_{\ell\tau}}
    - \int K_m(z)\langle O_{x_0+\ell^\alpha z}\rangle_{\gamma_{\ell\tau}}\,dz\right|
  \nonumber\\
  &\qquad \le C_m\big(\ell^{-1} + \ell^{18 - m(1/2-\alpha)}\big).
  \label{eq:de-average}
\end{align}
For interval energy $O=h[\mathbf{1}_J]$, taking $\alpha=13/28$ and $m>504$ turns the integral in~\eqref{eq:de-average} into a signed test of~\eqref{eq:mesoscopic-energy}, proving $\langle h[\mathbf{1}_{x_0+J}]\rangle_{\gamma_{\ell\tau}}\to|J|e_\infty$. Together with ordinary trace convergence, compressing below a finite Neumann energy and bounding off-diagonal trace norms by the geometric mean of the diagonal traces upgrades ordinary trace convergence to~\eqref{eq:thm1-interval}. In turn, weighted trace convergence bounds the integrated $L^1$ contact error on a fixed window by $c^{-1}$ times the weighted trace error via duality and Ref.~\cite{Wen2026Currents} (Supp.~T1.1). Applying~\eqref{eq:de-average} a second time to $O=\mathcal{C}_y$ with $\alpha=0$ and $m>36$ then recovers the pointwise continuous contact~\eqref{eq:thm1-contact}.

\subsection{Uncut energy current and band interference}
\label{subsec:energy-current}

The cubic energy current requires control of fourth moments and cross terms~\cite{SM} (L6--L10). Put $V_{\rm in}=Q_{\ell,R}[u]$, $W_t=e^{-itH}V_{\rm in}e^{itH}$, $A_0=-\log\Sigma_\tau$, $B_0=-\log\gamma_{\ell\tau}$, $\Xi=\gamma_{\ell\tau}^{1/2}$, and $\mathcal{L}Z=A_0Z-ZB_0$. Then $A_0-B_0=V_\tau-W_t+c_*$ for a scalar $c_*$; we estimate $M_2=\|\mathcal L\Xi\|_2^2$.

The crucial input is the commutator estimate~\cite{SM} (Sec.~L7)
\begin{equation}
  \|[W_t,\Xi]\|_2^2 \le C\ell.
  \label{eq:commutator-bound}
\end{equation}
At preparation, truncate $V_{\rm in}$ in range at $\ell^{1/8}$ and call the result $F$. The scalar inequality $(\sqrt{x}-\sqrt{y})^2\le (x-y)(\log x-\log y)/4$ in the eigenbasis of $\Gamma=\Gamma^u_{\ell,R}$ bounds $\|[F,\Gamma^{1/2}]\|_2^2$ by a quarter of the mean double commutator $\langle[F,[-\log\Gamma,F]]\rangle_\Gamma$. The bulk and contact estimates on a localized copy give~\eqref{eq:commutator-bound}. Splitting the logarithmic difference at scale $\ell$ and absorbing the tail with this commutator bound (L7) gives
\begin{equation}
  M_2 \le C(1+P)^C\ell\big(D(\gamma_{\ell\tau}\Vert\Sigma_\tau)+1\big)
      \le \ell^{10/7+o(1)} = o(\ell^{3/2}).
  \label{eq:M2-bound}
\end{equation}

Decompose the spatial observation region into cells of length $l_i\asymp L_0=\sqrt{\ell}$ separated by the empty strips of the cut isometry, and project each cell onto the typical energy band $H_i \le 2C_1 l_i$ ($+$) and its exceptional complement ($-$). Let $e_\pm,q_\pm$ sum the unnormalized energies and fourth-order moments over cells and cut choices. From~\eqref{eq:M2-bound} and the localization estimates of Sec.~L8 of Ref.~\cite{SM},
\begin{equation}
  e_- = O(\sqrt{\ell}), \qquad
  q_- = o(\ell^{3/2}), \qquad
  e_+ = O(\ell).
  \label{eq:band-exceptional}
\end{equation}
For the typical band on a homogeneous reference circle of length $s_0$, deleting $p$ Bethe integers shifts surviving roots by at most $C_2 p/s_0$ via the positive graph-Laplacian Jacobian of the Bethe equations, giving the uniform exponential fourth-moment bound~\cite{SM} (Sec.~L9)
\begin{equation}
  \mathbb{E}_w\exp\!\big(\epsilon Q_4 \mathbf{1}_{H\le C s_0}/s_0\big) \le C',
  \label{eq:exp-Q4}
\end{equation}
which transfers by entropy comparison to yield $q_+ = O(\ell)$~\cite{SM} (Sec.~L9).

Freeze the probe on the cut cells before splitting the energy bands. The interpolation inside empty strips costs $O(\ell^{-1/4}\|f'\|_\infty+\ell^{-2}\|f''\|_\infty)$ after normalization. The cubic spectral charge commutes with energy projections. In the remaining pair-face term, splitting the tangential derivative into two half-derivatives bounds the exceptional diagonal by $C\|f\|_\infty\sqrt{e_-q_-}$ and the mixed term by
\begin{equation}
  C\|f\|_\infty (e_+ q_+ e_- q_-)^{1/4} = o(\ell)\|f\|_\infty,
  \label{eq:band-cross}
\end{equation}
where directly pairing a typical first derivative with an exceptional second derivative would have failed. Finally, because $q_+ = O(\ell)$ controls the weak convergence of second and tangential derivatives on the typical band while weighted trace~\eqref{eq:thm1-interval} provides strong convergence of first derivatives and pair traces, each bilinear pairing in $\mathcal{J}_h$ converges to its homogeneous GHD value, establishing~\eqref{eq:thm1-energy-flux}~\cite{SM} (Sec.~L10).

\subsection{Why weighted trace alone cannot fix point contact}
\label{subsec:point-contact-sharp}

The continuous contact at a point is strictly more sensitive than the weighted state on an interval. Write $\mathcal C_\nu$ for the thermal contact in infinite volume.

\begin{proposition}[Point contact failure despite uniform weighted trace]
\label{prop:contact}
Fix $X_0\in\mathbb{R}$ and $T>0$. Along rings with $R\ge\ell^4$ (taking $\Gamma_0=\sigma_R$ otherwise), there exists a family of two-particle rank-one perturbations $\Gamma_0 = (1-\|F\|^2)\sigma_R + |F\rangle\langle F|$ such that as $\ell\to\infty$:
\begin{enumerate}
  \item $D_R(\Gamma_0)\to 0$ and the total excess energy vanishes as $O(1/\log R)$;
  \item for every fixed bounded interval $J$, the weighted trace error $\sup_{X,\tau}\|\gamma_{\ell,X,\tau}^J - (\sigma_R)_J\|_{1,J} \to 0$ uniformly in space and time;
  \item the initial point-contact discrepancy $\sup_x|\langle\psi^{\dagger 2}\psi^2(x)\rangle_0 - \mathcal{C}_\nu|\to 0$ uniformly;
  \item yet at the focal event $(\ell X_0, \ell T)$, the point contact exhibits a macroscopic excess:
  \begin{equation}
    \langle\psi^{\dagger 2}\psi^2(\ell X_0)\rangle_{\ell T}
    - \mathcal{C}_\nu \longrightarrow 2.
    \label{eq:contact-jump}
  \end{equation}
\end{enumerate}
\end{proposition}

Appendix~\ref{app:contact} constructs the example by coherently adding amplitudes from $m\asymp\log R$ orthogonal two-body bands. The energy adds quadratically, decaying as $O(1/m)$.

\section{Registration Criteria for Slowly Refined Preparations}
\label{sec:registration}

There is a fundamental difference between a single fixed smooth preparation~\eqref{eq:Gibbs} and a sequence of individually smooth preparations whose spatial or spectral resolution increases with the scales $(\ell,R)$. Consider a sequence of smooth spatially localized symbols $u^{(n)}$ satisfying~\eqref{eq:u-moments} for each $n$ (without a uniform derivative bound as $n\to\infty$), with initial TBA fields $(\theta_{n0},r_{n0})$ obeying~\cite{SM} (Sec.~R5)
\begin{align}
  \theta_{n0}(X,k) &\le F(k) \quad\text{as in~\eqref{eq:envelope}}, \nonumber\\
  r_{n0}(X,k)\,dX\,dk &\rightharpoonup \rho_0(X,k)\,dX\,dk
  \quad\text{locally}, \nonumber\\
  \sup_n \int I_\nu(r_{n0}(X))\,dX &< \infty,
  \label{eq:R5-hyp}
\end{align}
where $I_\nu(r) = \int g_r(k)D_{\mathrm{Ber}}(\theta\Vert\theta_\nu)\,dk$. When statements include the uncut energy flux $\mathcal{J}_h$, we impose additionally $\int |k|^3 F(k)\,dk < \infty$.

Using Theorem~\ref{thm:local} at each stage $n$, one determines increasing scale thresholds $L_n,B_n\to\infty$ strictly from initial symbol bounds and static homogeneous equilibrium moduli (defined on compact classes of drives $\mathcal{K}_n$ with no dynamical rate assumption on the quantum evolution~\cite{SM}, Sec.~R5). Taking $n=n(\ell,R)\to\infty$ along any schedule satisfying $\ell\ge L_n$ and $R/\ell\ge B_n$ (stabilizing at fixed $\ell$ as $R\to\infty$ in the thermodynamic-first order) defines a \emph{slow refinement}. Along any slow refinement, Theorem~\ref{thm:local} ensures that the quantum readings are resolved uniformly on compact time intervals by the individual smooth GHD trajectories $(\theta_n,r_n,j_n)$~\cite{SM} (Sec.~R5):
\begin{align}
  \sup_{X\in I}\|\gamma_{\ell,X,\tau}^J - \omega_{\theta_n(X,\tau)}^J\|_{1,J}
  &\longrightarrow 0, \nonumber\\
  (\mathcal{J}_h)_\ell(f,\tau)
  - \iint f(X)k^2 j_n(X,\tau,k)\,dX\,dk
  &\longrightarrow 0,
  \label{eq:resolved}
\end{align}
together with the corresponding limits for point contact, stress, and bounded-mark currents. Comparing the quantum state at a prescribed time $\tau$ with the target trajectory $(\theta,\rho,j_*)$ generated from $\rho_0$ therefore reduces to testing whether fine initial oscillations at distinct rapidities register coherently at $\tau$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\columnwidth]{registration.pdf}
  \caption{Initial sampling at a chosen time (schematic). (a) At each rapidity two nearby intercepts give two initial normal coordinates. (b) The positive square tests the interval state; the signed density-current difference permits cancellation. Here $r=W_1$ and $j=W_{2k}$ in Eq.~\eqref{eq:W-weights}.}
  \label{fig:registration}
\end{figure}

For each member $n$, define the initial normal coordinate $Y_{n0}$, normal-coordinate filling $U_n$, and primitive $M_n$ purely from the initial profile:
\begin{align}
  Y_{n0}(X,k) &= X + K*\!\int_0^X r_{n0}(Z,\cdot)\,dZ, \nonumber\\
  U_n\big(Y_{n0}(X,k),k\big) &= \theta_{n0}(X,k), \nonumber\\
  M_n(y,k) &= \frac{1}{2\pi}\int_0^y U_n(z,k)\,dz.
  \label{eq:normal-init}
\end{align}
For a chosen Euler clock $\tau$, iterate the contraction
\begin{equation}
  D^{i+1}(X,\tau,k) = X - 2k\tau + \big(K*M_n(D^i(X,\tau,\cdot),\cdot)\big)(k)
  \label{eq:D-iter}
\end{equation}
from $D^0 = X-2k\tau$ to the accuracy set by the \emph{initial} spatial modulus of $U_n$, and evaluate the sampled initial filling labels $u_{n,X}^\tau(k) = U_n(D^i(X,\tau,k),k)$~\cite{SM} (Sec.~R6). Retaining the fine displacement in~\eqref{eq:D-iter} is essential: replacing $M_n$ by its weak limit destroys the phase correlation responsible for registration.

\subsection{Positive test for full local interval states}
\label{subsec:pos-test}

Fix a countable separating family of real tests $b\in C_c^\infty(\mathbb{R})$ and a smooth nonnegative unit-integral mollifier $\varphi_\delta$ supported in $[-\delta,\delta]$ and strictly positive near $0$. Writing $\Delta_z u_{n,X}^\tau = u_{n,X+z}^\tau - u_{n,X}^\tau$, the \emph{positive registration test} at clock $\tau$ is
\begin{equation}
  \lim_{\delta\downarrow 0}\limsup_n
  \int_I dX\int dz\,\varphi_\delta(z)
  \left|\int b(k)\Delta_z u_{n,X}^\tau(k)\,dk\right|^2 = 0
  \label{eq:pos-test}
\end{equation}
for every bounded interval $I$ and every $b$ in the separating family [Fig.~\ref{fig:registration}(b)]. Notice that~\eqref{eq:pos-test} compares two initial labels sampled at neighboring intercepts without invoking the target state.

\begin{theorem}[Interval-state criterion]
\label{thm:interval}
For any slow refinement~\eqref{eq:R5-hyp}--\eqref{eq:resolved} at a prescribed clock $\tau$, the positive registration test~\eqref{eq:pos-test} is equivalent to each of the following:
\begin{enumerate}
  \item For every fixed bounded interval $J$, $B\in\mathcal{B}(\mathcal{F}(J))$, and $f\in C_c^\infty(\mathbb{R})$,
  \begin{equation}
    \int f(X)\Tr\!\big(\gamma_{\ell,X,\tau}^J B\big)\,dX
    \longrightarrow
    \int f(X)\omega_{\theta(X,\tau)}^J(B)\,dX.
    \label{eq:thm2-weak}
  \end{equation}
  \item For every bounded $I$ and fixed $J$, the spatial mean of the energy-weighted trace distance~\eqref{eq:L1-weighted} vanishes.
\end{enumerate}
Both equivalences hold uniformly over a compact time interval $|\tau|\le T$ upon placing $\sup_{|\tau|\le T}$ inside the $\limsup_n$ in~\eqref{eq:pos-test}.
\end{theorem}

\emph{Why Theorem~\ref{thm:interval} holds.}---Pass to a subsequential Young-measure (graph) limit $\pi_X$ of the random local fillings $\theta_n(X,\tau,\cdot)$ on an enlarged spatial interval~\cite{SM} (Sec.~R7). Setting $B_b(\vartheta)=\int b\vartheta\,dk$, the diagonal squares in~\eqref{eq:pos-test} converge to second moments of $B_b$, while at fixed $\delta>0$ convolution by $\varphi_\delta$ is compact in $L^2$ and therefore pairs weak first moments in the cross term. Letting $\delta\downarrow 0$ yields
\begin{equation}
  2\int_I \Var_{\pi_X}(B_b)\,dX.
  \label{eq:variance-limit}
\end{equation}
Vanishing of~\eqref{eq:pos-test} forces $\pi_X$ to be a point mass almost everywhere; because the weak root density is fixed to $\rho(X,\tau)$, $\pi_X = \delta_{\theta(X,\tau)}$, which via continuity of $\vartheta\mapsto\omega_\vartheta^J$ in weighted trace norm~\cite{SM} (Sec.~R2) and~\eqref{eq:resolved} implies~\eqref{eq:L1-weighted} and~\eqref{eq:thm2-weak}. Conversely, equality of all weak readings~\eqref{eq:thm2-weak} yields $\int \omega_\vartheta\,d\pi_X(\vartheta) = \omega_{\theta(X,\tau)}$ on every finite interval for almost every $X$. Applying this identity to the centered spatial block averages $B_{L,b}$ of finite-range marks (using bounded count truncations and monotone convergence, valid even at singular fillings~\cite{SM}, Secs.~R2 and R7) yields
\begin{equation}
\begin{aligned}
 &\int |r[\vartheta](b)-\rho(X,\tau,b)|^2\,d\pi_X(\vartheta)\\
 &\quad\le\omega_{\theta(X,\tau)}\!\left((B_{L,b}-\rho(X,\tau,b))^2\right)\to0
\end{aligned}
  \label{eq:mean-ergodic}
\end{equation}
as $L\to\infty$ by mean ergodicity of the homogeneous target. Thus $\pi_X=\delta_{\theta(X,\tau)}$ a.e., forcing~\eqref{eq:pos-test} by translation continuity of the target field.

For a fixed center, spatially integrated variances are replaced by a one-intercept test for a specified target filling~\cite{SM} (R7):
\begin{equation}
  \int b(k)u_{n,X}^\tau(k)\,dk
  \longrightarrow \int b(k)\theta(X,\tau,k)\,dk
  \label{eq:center-test}
\end{equation}
for every separating $b$.

\subsection{Signed test for the current family and strict separation}
\label{subsec:signed-test}

To test the currents alone, form from $u=u_{n,X}^\tau$ the dressed density and current weights for $a(k)=1$ and $a(k)=2k$:
\begin{equation}
  W_{a,n}(X,k) = \frac{u(k)}{2\pi}\sum_{d\ge 0}(\mathcal{T}u)^d a(k),
  \qquad (\mathcal{T}u)h = \mathcal{T}(uh),
  \label{eq:W-weights}
\end{equation}
where the bare $2k$ is extracted before iterating the $\kappa$-contraction. With $\Delta_z W_a(k) = W_{a,n}(X+z,k)-W_{a,n}(X,k)$, define the signed bilinear contraction
\begin{equation}
\begin{aligned}
  &\mathcal D_{n,\delta}(f,b;\tau)=\int dX\,f(X)\int dz\,\varphi_\delta(z)\\
  &\quad\times\int dk\,b(k)\big[\Delta_z W_1(k)(K*\Delta_z W_{2k})(k)\\
  &\hspace{68pt}-\Delta_z W_{2k}(k)(K*\Delta_z W_1)(k)\big],
\end{aligned}
  \label{eq:D-signed}
\end{equation}
where the subscript $2k$ denotes $p\mapsto 2p$ at argument $p$. The \emph{signed registration test} is
\begin{equation}
  \lim_{\delta\downarrow 0}\limsup_n |\mathcal{D}_{n,\delta}(f,b;\tau)| = 0
  \qquad \forall\, f,b\in C_c^\infty(\mathbb{R}),
  \label{eq:signed-test}
\end{equation}
with the absolute value taken \emph{outside} both rapidity and both spatial integrations [Fig.~\ref{fig:registration}(b)].

\begin{theorem}[Current criterion and inequivalence to interval states]
\label{thm:flux}
Consider a slow refinement~\eqref{eq:R5-hyp}--\eqref{eq:resolved}.
\begin{enumerate}
  \item[(a)] At a prescribed clock $\tau$, the signed registration test~\eqref{eq:signed-test} is necessary and sufficient for simultaneous convergence of all spatially tested bounded-mark currents,
  \begin{equation}
    (\mathcal{J}_{b_R})_\ell(f,\tau)
    \longrightarrow \iint f(X)b(k)j_*(X,\tau,k)\,dX\,dk,
    \label{eq:thm3-flux}
  \end{equation}
  for every real Fourier mark $b$ and every $f\in C_c^\infty(\mathbb{R})$. When~\eqref{eq:signed-test} holds, the tested physical stress $\Pi_\ell(f,\tau)$ and smeared contact $\mathcal{C}_\ell(f,\tau)$ also converge to their GHD values, and under $\int|k|^3 F(k)\,dk<\infty$ so does the uncut physical energy flux $(\mathcal{J}_h)_\ell(f,\tau)$. Compact-time uniformity holds with $\sup_{|\tau|\le T}|\mathcal{D}_{n,\delta}|$ inside $\limsup_n$.
  \item[(b)] The signed test~\eqref{eq:signed-test} is strictly weaker than the positive test~\eqref{eq:pos-test}: for any $T_*>0$, there exists a slow refinement whose spatial current probes---including stress, smeared contact, and the uncut energy flux in both limit orders---converge to their GHD values at \emph{every} fixed time $\tau$, yet at $\tau=T_*$ a bounded interval observable disagrees in a spatial test~\eqref{eq:thm2-weak}.
\end{enumerate}
\end{theorem}

\emph{Why part (a) holds.}---On any limiting Young-measure graph $\pi_X$, write $(r,j)$ for component densities and currents and bars for $\pi_X$-averages. Because every component individually obeys the TBA closure $r(K*j) - j(K*r) = j - 2kr$ pointwise in rapidity, the coincident-intercept terms in~\eqref{eq:D-signed} depend solely on first moments, while the compact spatial convolution $\varphi_\delta$ pairs weak first moments in the separated terms. Sending $\delta\downarrow 0$ evaluates~\eqref{eq:D-signed} as twice the $fb$-integral of the constitutive defect~\cite{SM} (Sec.~R8)
\begin{align}
  G &= \mathbb{E}_{\pi_X}\!\big[r(K*j) - j(K*r)\big]
       - \big[\bar r(K*\bar j) - \bar j(K*\bar r)\big]
       \nonumber\\
    &= (1 + K*\bar r)\bar j - \bar r(K*\bar j) - 2k\bar r.
  \label{eq:constitutive-defect}
\end{align}
Since $\bar r = \rho$, the difference $d = \bar j - j_*$ satisfies $d = \theta(K*d)/(2\pi)$ whenever $G=0$, which forces $d=0$ by the $\kappa$-contraction. Hence~\eqref{eq:signed-test} is equivalent to $\bar j = j_*$ a.e., which yields~\eqref{eq:thm3-flux} together with stress, smeared contact (using linearity of $e$ in $\rho$), and the uncut energy flux via~\eqref{eq:resolved}.

\emph{Why part (b) holds: an exact flux-matching nonconstant mixture.}---To show that $G\equiv 0$ does not force $\pi_X$ to be a point mass, let $\theta_b = \theta_\nu$ be the even thermal filling and pick a smooth even probability density $\mu_0$ supported in $(-1,1)$ with $\sigma^2 = \int s^2\mu_0(s)\,ds > 0$. For a uniform angle $\phi\in[0,2\pi)$, put $z=(\sqrt{2}\cos\phi,\sqrt{2}\sin\phi)$ (so $\mathbb{E}z_i=0$, $\mathbb{E}z_i z_j = \delta_{ij}$) and define on a band $k=ws$ of small width $w>0$~\cite{SM} (Sec.~R10)
\begin{equation}
  \vartheta_\phi(k) = \theta_b(k) + a\mu_0(s)\big[z_1 + z_2 H(s)\big],
  \qquad |s|\le 1,
  \label{eq:band-family}
\end{equation}
and $\vartheta_\phi(k)=\theta_b(k)$ outside $|k|\le w$. Here $G = \bar A\bar j - \bar V\bar r$ vanishes identically outside the band, and inside it satisfies the automatic integral compatibility $\int G\,dk = 0$ because $\int j_\phi\,dk = 2\int k r_\phi\,dk$ holds for every $\phi$. Letting $B(k,p)$ be the smooth kernel of $(1-\mathcal{T}\theta_b)^{-1}\mathcal{T}$ (with $B(0,0)>0$ and odd background $V_b'(0)\ge 2$), both rescaled dressings $D_\phi(s)=A_\phi(ws)$ and $D_\phi(s)=V_\phi(ws)/w$ satisfy
\begin{equation}
\begin{aligned}
  &D_\phi(s)-D_b(s)=aw\int_{-1}^1 B(ws,wt)\mu_0(t)\\
  &\hspace{65pt}\times[z_1+z_2 H(t)]D_\phi(t)\,dt.
\end{aligned}
  \label{eq:rescaled-dressing}
\end{equation}
Canceling $\mu_0(s)$ algebraically in $G$ and dividing by $\frac{a^2 w^2}{2\pi}A_b(0)V_b'(0)B(0,0)$ produces a smooth map into the closed mean-zero subspace $\mathcal{E}=\{H:\int\mu_0 H=0\}$ whose $w\to 0$ limit is
\begin{equation}
  -s + H(s)\int_{-1}^1 t\mu_0(t)H(t)\,dt = 0.
  \label{eq:H-limit}
\end{equation}
At $H_0(s)=s/\sigma\in\mathcal{E}$, the Fr\'echet derivative $h\mapsto \sigma h + H_0\int t\mu_0 h$ acts as $\sigma$ on the kernel of the functional and as $2\sigma$ on $\mathrm{span}\{H_0\}$---strictly invertible. The implicit function theorem yields an exact smooth solution $H=H_{a,w}$ for small positive $a,w$, making $G\equiv 0$ identically at every rapidity while the angular law remains genuinely nonconstant.

To realize this law at $T_*>0$ by exact smooth initial preparations, replace $a$ by a smooth compact spatial profile $a(Z)$ positive on an open set, denote the resulting terminal root family by $\mathcal{R}(Z,\phi,k)$ with average $r_{\mathrm{av}}(Z,k)=\langle\mathcal{R}(Z,\phi,k)\rangle_\phi$, and set $r_\epsilon(Z,k)=\mathcal{R}(Z,Z/\epsilon,k)$. Evolving $r_\epsilon$ backward from $T_*$ to $\tau=0$ generates smooth compact-excess-filling inverse drives~\eqref{eq:Gibbs}. Letting $Q(Z,\phi,k)$ be the zero-angular-mean periodic primitive of $\mathcal{R}-r_{\mathrm{av}}$ in $\phi$, the spatial primitives differ by $\epsilon[Q(Z,Z/\epsilon,k)-Q(0,0,k)]+O(\epsilon^2 G_0(k))$ for a Gaussian majorant $G_0$, so the terminal foot $Z_\epsilon$ satisfies the angular lift relation~\cite{SM} (Sec.~R10)
\begin{equation}
\begin{aligned}
 \Lambda_{Z,k}(\phi)&:=\phi+\frac{(K*Q)(Z,\phi,k)}{A_{\rm av}(Z,k)}\\
 &= Z/\epsilon+d_\epsilon(X,\tau,k)+O(\epsilon),\\
 \partial_\phi\Lambda_{Z,k}(\phi)&=A_{\mathcal R}(Z,\phi,k)/A_{\rm av}(Z,k)>0,
\end{aligned}
  \label{eq:angle-lift}
\end{equation}
where $Z=Z(X,\tau,k)$ is the terminal foot of $r_{\mathrm{av}}$ and $d_\epsilon$ is bounded in $C_k^1$ on compacts. Away from $T_*$, the dressed crossing bound gives $|\partial_k Z|\ge 2(1-\kappa)|T_*-\tau| > 0$, so integration by parts in $Z/\epsilon$ kills every nonzero Fourier mode uniformly on compact sets separated from $T_*$. The zero mode averages over $\phi$ with Jacobian weight $A_{\mathcal{R}}/A_{\mathrm{av}}$, yielding
\begin{equation}
  \left\langle\frac{2\pi\mathcal{R}}{A_{\mathcal{R}}}\,
              \frac{A_{\mathcal{R}}}{A_{\mathrm{av}}}\right\rangle_\phi
  = \frac{2\pi r_{\mathrm{av}}}{A_{\mathrm{av}}},
  \label{eq:jacobian-cancel}
\end{equation}
which equals the reference filling. Thus both the initial state and every fixed time $\tau\neq T_*$ converge to the smooth reference in weighted interval trace and all fluxes, while at $\tau=T_*$ periodic spatial averaging realizes the exact mixture~\eqref{eq:band-family}, where $G\equiv 0$ guarantees convergence of every flux (including stress, smeared contact, and uncut energy flux) yet~\eqref{eq:mean-ergodic} rules out agreement of all weak interval readings.

\subsection{Time quantifiers, dressed crossings, and limit order}
\label{subsec:time-quantifiers}

Two label curves for distinct clocks intersect with slope difference at least twice their time separation in normal coordinates~\cite{SM} (R9). The crossing estimate controls the Gram kernel away from the time diagonal; the diagonal strip has small norm. Thus the absolute error of each tested current tends to zero in time $L^1$ for slow refinements, with a third moment for the energy flux. For a fixed probe only finitely many clocks can have a limiting lower error above any positive threshold. Compare Ref.~\cite{HanKwan2010}, Sec.~2, for kinetic averaging.

Nevertheless, the order of time and resolution limits does not commute: sliding the focal clock across a sequence of fine time grids yields a bad subsequence at every clock in a macroscopic interval~\cite{SM} (Sec.~R11). Similarly, Supplemental Material~\cite{SM} (Sec.~R11) constructs two slow refinements sharing identical \emph{limiting} one-rapidity histograms and identical entropy cost while differing in registration at $T_*$. Note that the problem addressed here concerns a single-time expectation on a fixed spatial detector, distinct from the macroscopic multi-point correlation limits studied in~\cite{DoyonPerfettoSasamotoYoshimura2022}. In the next section we strengthen these asymptotic coincidences to exact equalities already on every large finite ring.

\section{Matched Finite-Ring Preparations and a Single Initial Discriminator}
\label{sec:matched}

How much microscopic information at $t=0$ can agree \emph{exactly in finite volume} while the forward current at a prescribed time $T>0$ still differs?

\begin{theorem}[Matched finite-ring preparations with distinct currents]
\label{thm:matched}
Fix $T>0$ and a nonzero nonnegative probe $f\in C_c^\infty(\mathbb{R})$. There exist two sequences of finite-ring preparations $\Gamma_{\mathrm{b}},\Gamma_{\mathrm{g}}$ sharing a common initial thermal (or smooth nonuniform nonthermal) local equilibrium such that, simultaneously on every large finite ring:
\begin{enumerate}
  \item $\Gamma_{\mathrm{b}}$ and $\Gamma_{\mathrm{g}}$ have the same density-matrix spectrum, thermal relative entropy $D_R$, complete joint probability law of particle positions and number in every sector, probability of every Bethe root set, and moduli of all matrix elements in the Bethe eigenbasis.
  \item There are $n\to\infty$ disjoint control regions, each consisting of a pair of parity-reflected intervals, such that tracing out \emph{any one} control region leaves the exact same reduced density matrix on the entire complement. In particular, all factorial $p$-particle reduced density kernels with $2p<n$ agree identically, including off-diagonal kernels at arbitrary separations.
\end{enumerate}
Both sequences have the same limiting initial energy-weighted interval states, uniform local energy tails, and the same limiting excess entropy cost $4\mathcal{E}>0$ per Euler length (with $\mathcal{E}$ in~\eqref{eq:band-entropy}). Their deterministic weak rapidity path, tested particle, momentum, and energy densities, and particle current coincide uniformly on compact forward times. For $\Gamma_{\mathrm{g}}$, all bounded-mark currents, physical stress, uncut physical energy flux, prescribed-center energy-weighted interval states, and continuous point contact converge to their GHD predictions uniformly on compact forward times. For $\Gamma_{\mathrm{b}}$, these limits hold away from $T$, whereas at $\tau=T$ the stress, uncut energy flux, and the current of a fixed bounded finite-range mark $e_\sharp$ on $f$ are strictly smaller than predicted, the tested contact is strictly larger, and even the spatially averaged interval state differs (with vanishing time-$L^1$ error and no time impulse). All limits hold both jointly and in the thermodynamic-first order.
\end{theorem}

The missing information separating $\Gamma_{\mathrm{b}}$ from $\Gamma_{\mathrm{g}}$ is detected by a single direction-sensitive initial charge reading across all mixtures on the finite settings constructed below~\cite{SM} (Secs.~IN1, IN8--IN9).

\begin{theorem}[Single deciding initial experiment]
\label{thm:discriminator}
Consider the family of all probability mixtures over the finite settings of Sec.~\ref{subsec:matched-proof} at each resolution (with arbitrary resolution-dependent weights), using the common conditional preparations, translation mixing, and scale schedule of Supplemental Material~\cite{SM} (Secs.~IN3, IN8). There exist a fixed smooth left-hand mask $g\in C_c^\infty(\mathbb{R})$, a fixed frequency $u\in\mathbb{R}$, a known constant $m\neq 0$, a vanishing control increment $\delta\downarrow 0$, and positive constants $\Delta_e>0$ (independent of the mixture weights) for $e\in\{k,k^2,e_\sharp\}$ such that the initial probability
\begin{equation}
  p_{\ell,R} = \Pr_{\Gamma_0}\!\left(
    \left|\ell^{-1}q_{\sin(u\,\cdot)}[g_\ell] + \delta m\right|
    < \tfrac{1}{2}|m|\delta\right)
  \label{eq:discriminator}
\end{equation}
governs the forward fluxes and contact at $\tau=T$ via
\begin{align}
  J_e^\ell(f,T) &= \bar J_e(f,T) - p_{\ell,R}\Delta_e + o(1),
  \nonumber\\
  \mathcal{C}_\ell(f,T) &= \int f(X)\bar{\mathcal{C}}(X,T)\,dX
                           + p_{\ell,R}\frac{\Delta_k}{c} + o(1),
  \label{eq:linear-gap}
\end{align}
where $J_k^\ell=\Pi_\ell$, $J_{k^2}^\ell=(\mathcal{J}_h)_\ell$, $J_{e_\sharp}^\ell=(\mathcal{J}_{e_\sharp})_\ell$, and bars denote predictions from the common limiting initial field. Consequently, $p_{\ell,R}\to 0$ is necessary and sufficient in this family for full forward recovery (realized with $p_{\ell,R}\to 1$ for $\Gamma_{\mathrm{b}}$ and $p_{\ell,R}\to 0$ for $\Gamma_{\mathrm{g}}$).
\end{theorem}

\subsection{Relative-to-thermal packet transport and marginal erasure}
\label{subsec:matched-proof}

We now explain the three ingredients underlying Theorems~\ref{thm:matched} and~\ref{thm:discriminator}~\cite{SM} (Secs.~IN2--IN9).

\emph{1. Scattering-shift accumulation in relative heights.}---Denote thermal background quantities by subscript $\nu$, put $P_\nu = \theta_\nu/(2\pi)$, $S = (1-P_\nu K)^{-1}$, $D_\nu = A_\nu^{-1}KS$, and represent any root profile by the relative height $z = (1-P_\nu K)(r-r_\nu)$~\cite{SM} (Sec.~IN2). Then
\begin{equation}
\begin{gathered}
 r=r_\nu+Sz,\quad A=A_\nu(1+D_\nu z),\quad \theta=\theta_\nu+2\pi z/A,\\
 j-j_\nu=S(vz),\quad \partial_\tau z+\partial_X(vz)=0,
\end{gathered}
  \label{eq:rel-height}
\end{equation}
and compact support of $z$ guarantees compact excess filling. Letting $U(X,\tau,k)=\int_{-\infty}^X z(Y,\tau,k)\,dY$, both $U$ and $X-\tau v_\nu + D_\nu U$ are constant along characteristics of rapidity $k$, so the initial foot $Z_k$ solves
\begin{equation}
  Z_k + (D_\nu U_0)(Z_k,k) = X - \tau v_\nu(k) + (D_\nu U)(X,\tau,k).
  \label{eq:rel-foot}
\end{equation}
Crucially, decomposing $z_0$ into packets transports every packet by the same velocity and Jacobian, and because $1,v_\nu,D_\nu d$ are real analytic and linearly independent on every open interval for smooth compact $d\neq 0$, a fast band $B$ can be placed where $v_\nu'$ and $(S^*(k^2)/A_\nu)'$ are strictly positive.

\emph{2. Parity-reflected geometry and two laws with identical proper marginals.}---For integer settings $\xi=(\xi_1,\dots,\xi_n)$, define the involution $\mathcal{I}\xi = (-\xi_1,\dots,-\xi_{n-1},1-\xi_n)$ with sum $s=\sum_{i=1}^n\xi_i$ and $\sum_i(\mathcal{I}\xi)_i = 1-s$. Set $M=2^{3n}$, $\delta=M^{-3}$, and $\epsilon=\delta^2$, restricting to settings with $|\xi_i|,|(\mathcal{I}\xi)_i|\le nM+1$ so $\delta n(nM+1)\to 0$ while $\delta/\epsilon\to\infty$. Choose $0\le a\le 1$ smooth, equal to $1$ near $\supp f$, $0\le b\in C_c^\infty(B^\circ)$ positive on an interval, $n$ unit-integral smooth bumps $\varphi_i$ placed in the middle thirds of $n$ equal subintervals of a left controller interval $C$, and a smooth $d\neq 0$ supported on a compact negative band slower than $B$. Assemble the symmetric initial height~\cite{SM} (Sec.~IN2)
\begin{align}
  F(X,k) &= \eta b(k)a\big(X+Tv_\nu(k)\big)
            \cos\!\left(\frac{X+Tv_\nu(k)}{\epsilon}\right),
            \nonumber\\
  z_L(X,k) &= F(X,k) + F(X,-k) \nonumber\\
           &\quad + \delta\sum_{i=1}^n\varphi_i(X)
                    \big[\xi_i d(k) + (\mathcal{I}\xi)_i d(-k)\big],
                    \nonumber\\
  z_0(X,k) &= z_L(X,k) + z_L(2L_0-X,-k) + z_{0,A}(X,k),
  \label{eq:matched-profile}
\end{align}
where $z_{0,A}$ is an optional small smooth packet even in $X-L_0$ and $k$ on a third disjoint band (yielding a thermal or smooth nonuniform nonthermal reference). The bands and $L_0$ are arranged so that before reaching $\supp f$ at time $T$, the fast positive packet $F(X,k)$ overtakes \emph{only} the weak negative-band controls $\delta\sum_i\xi_i\varphi_i(X)d(k)$ on the left side, while the positive controls $\delta\sum_i(\mathcal{I}\xi)_i\varphi_i(X)d(-k)$ move to the right and have not yet crossed it, and the reflected right-hand copy remains spatially disjoint through $T+h_0$. By~\eqref{eq:rel-foot}, the integrated scattering displacement accumulated by the fast band from the passed weak packets is proportional to $\delta s$, shifting its phase at the detector by $O(\delta s/\epsilon)$: $s=0$ preserves phase registration and focuses the oscillation at $\tau=T$ (producing the finite-band curvature gaps $\Delta_e>0$ for $e=k,k^2,e_\sharp$~\cite{SM}, Sec.~IN4), whereas every $s\neq 0$ imparts a rapidly growing phase shift that disperses the band.

To match every proper marginal while separating $s=0$ from $s=1$, let $P_h$ ($h=0,1$) draw $\xi_1,\dots,\xi_{n-1}$ independently and uniformly on $\mathbb{Z}\cap[-M,M]$ and set $\xi_n = h - \sum_{i<n}\xi_i$, so $\mathcal{I}_\# P_0 = P_1$. On signed measures $\mu=P_0-P_1$, let $\Pi_i$ ($i<n$) replace entry $i$ by $0$ and let $\Pi_n$ replace $\xi_n$ by an independent fair choice of $0$ or $1$. These commuting total-variation contractions commute with $\mathcal{I}_\#$, obey $\Pi_n\mu=0$ and $\|\Pi_i\mu\|=2/(2M+1)$ ($i<n$), and define~\cite{SM} (Sec.~IN2)
\begin{equation}
  \lambda = \prod_{i=1}^n(1-\Pi_i)\mu, \qquad
  P_{\mathrm{b}} = \frac{\lambda_+}{\|\lambda_+\|}, \qquad
  P_{\mathrm{g}} = \frac{\lambda_-}{\|\lambda_-\|}.
  \label{eq:marginal-erasure}
\end{equation}
Because $\|\lambda-\mu\|\le 2(2^n-1)/(2M+1)=O(2^n/M)\to 0$ while $P_0,P_1$ have disjoint supports, one obtains simultaneously $\Pi_i\lambda=0$ (exact equality of all $(n-1)$-entry marginals), $\mathcal{I}_\# P_{\mathrm{b}} = P_{\mathrm{g}}$, and
\begin{equation}
  P_{\mathrm{b}}(s=0) \longrightarrow 1, \qquad
  P_{\mathrm{g}}(s=0) \longrightarrow 0.
  \label{eq:sum-concentration}
\end{equation}
In contrast to bounded independence on a fixed binary cube~\cite{Diakonikolas2009} (Theorem~1.2), the growing integer alphabet allows rare large-magnitude settings to match every proper marginal (and all low-order moments of $s$) while concentrating nearly all probability mass on distinct values of $s$.

\emph{3. Finite-ring symmetries and directional readout.}---The construction uses filtered periodic cells, paired by reflection, and a common filtered exterior~\cite{SM} (IN3). The dependence on each $\xi_i$ is confined to its own pair of control regions. Tracing out that pair therefore reduces the comparison to the equal proper marginals. The involution on settings implements complex conjugation in position space. Reflection invariance about $L_0$ returns the reversed Bethe roots, so the probabilities and the moduli of the Bethe matrix elements also agree. Complex conjugation reverses the time direction.

Averaging the preparation once before evolution over a small common translation of width $\alpha_n\ll\epsilon_n$ preserves every finite-ring equality and upgrades spatial $L^1$ interval and contact convergence to uniform prescribed-center convergence with the error bounded by (for each fixed stage)~\cite{SM} (Sec.~IN8)
\begin{equation}
  \frac{C}{\alpha_n}\int_{I+[-\alpha_n,\alpha_n]} d_{\ell,J}(X,\tau)\,dX + \frac{1}{n},
  \label{eq:trans-mix}
\end{equation}
where $d_{\ell,J}$ is the weighted error before averaging relative to the smooth target at that stage. The weak controls carry vanishing entropy cost, while the four spatially or spectrally separated fast bands each contribute the strictly positive excess cost per Euler length~\cite{SM} (Sec.~IN8)
\begin{equation}
\begin{aligned}
 \mathcal E&=\iint\frac{A_\nu}{2\pi}\left\langle D_{\rm Ber}(\theta_v\Vert\theta_\nu)\right\rangle_v dY\,dk,\\
 \theta_v&=\theta_\nu+2\pi\eta b(k)a(Y)\cos v/A_\nu,
\end{aligned}
  \label{eq:band-entropy}
\end{equation}
where the average is over a uniform phase $v$ and $\bar\Sigma_0$ is the reference preparation without the fast or control packets. Thus $D(\Gamma_i\Vert\bar\Sigma_0)/\ell\to 4\mathcal{E}$ for both $i=\mathrm{b},\mathrm{g}$.

Finally, to prove Theorem~\ref{thm:discriminator}, take $g\in C_c^\infty(\mathbb{R})$ equal to $1$ on the left controller interval $C$ and $0$ on all other initial packets. Because $d$ is supported on a one-sided rapidity band and $S$ is parity equivariant and invertible, Fourier uniqueness provides a frequency $u$ such that $m=\int\sin(uk)(Sd)(k)\,dk \neq 0$. Thermal and even reference backgrounds contribute zero, while $d(-k)$ contributes $-m$, so the conditional initial expectation of $\ell^{-1}q_{\sin(u\,\cdot)}[g_\ell]$ equals~\cite{SM} (Sec.~IN8)
\begin{equation}
\iint g(X)\sin(uk)r_0(X,k)\,dk\,dX=\delta m(2s-1).
  \label{eq:readout-mean}
\end{equation}
By charge concentration on buffered count sectors, the measurement~\eqref{eq:discriminator} resolves the spacing $2|m|\delta$ between $s=0$ and $s\neq 0$, giving $p_{\ell,R} = P_n(s=0)+o(1)$. Since conditional readings match the GHD prediction uniformly for $s\neq 0$ and incur the uniform gaps $-\Delta_e$ (and $+\Delta_k/c$ for contact) at $\tau=T$ for $s=0$, averaging over any weight law $P_n$ yields~\eqref{eq:linear-gap}. Because $\Gamma_{\mathrm{b}}$ and $\Gamma_{\mathrm{g}}$ share the exact same joint position distribution in every number sector, no position-only imaging---however accurate---can substitute for the direction-sensitive measurement~\eqref{eq:discriminator}.

\section{Discussion}
\label{sec:discussion}

At fixed preparation resolution, translation regularity and the band estimates allow local measurements at a prescribed center. The two-body example isolates a further distinction: even the weighted interval state need not control point contact.

For slowly increasing resolution the signed contraction and the positive square separate all tested currents from interval-state recovery. The matched pairs show where position and population measurements lose relative phase information. Finding comparably economical initial tests for arbitrary coherent states remains open.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820341/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820341}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\appendix

\section{A coherent contact excess at a point}
\label{app:contact}

Restrict attention to rings with $R\ge\ell^4$ (using $\Gamma_0=\sigma_R$ otherwise). In the two-particle sector on $\mathbb{T}_R$, introduce center-of-mass and relative coordinates $y=(x_1+x_2)/2$ and $r=x_1-x_2$. Take even center momenta and positive relative wave numbers satisfying
\begin{align}
  P &\in \frac{4\pi}{R}\mathbb{Z}, &
  \alpha_q &= \arctan\!\left(\frac{c}{2q}\right), &
  \frac{qR}{2} - \alpha_q &\in \pi\mathbb{Z},
  \label{eq:two-body-quant}
\end{align}
with symmetric relative eigenfunctions
\begin{equation}
  u_q(r) = \frac{\cos(q|r|-\alpha_q)}{\cos\alpha_q},
  \qquad |r|\le\frac{R}{2},
  \label{eq:two-body-mode}
\end{equation}
extended $R$-periodically. Because $P\in(4\pi/R)\mathbb{Z}$ satisfies $e^{iPR/2}=1$ while $qR/2-\alpha_q\in\pi\mathbb{Z}$ enforces $u_q'(\pm R/2)=0$, the product modes $\phi_{P,q}(x_1,x_2)=e^{iPy}u_q(r)$ are single-valued, symmetric, and $R$-periodic in each coordinate individually. At coincidence they obey $u_q(0)=1$ and the repulsive contact cusp $u_q'(0+) = q\tan\alpha_q = \frac{c}{2}u_q(0)$, so $H_2 \phi_{P,q} = (\frac{1}{2}P^2 + 2q^2)\phi_{P,q}$. Their squared $L^2(\mathbb{T}_R^2)$ norms satisfy
\begin{equation}
  \|\phi_{P,q}\|_2^2
  = \frac{R^2}{2\cos^2\alpha_q}\!\left(1 + \frac{\sin(2\alpha_q)}{qR}\right)
  \asymp R^2
  \label{eq:mode-norm}
\end{equation}
uniformly for $q\ge 1$.

Fix smooth nonnegative functions $g_1,g_2\in C_c^\infty(1,2)$ of unit integral $\int g_1 = \int g_2 = 1$. For dyadic scales $b=4^j$ lying in $[R^{3/5},R^{7/10}]$---giving $m\asymp\log R$ pairwise disjoint momentum bands $(b,2b)$---define the two-particle wave packets
\begin{align}
  F_b(x_1,x_2)
  &= \left[\frac{4\pi}{Rb}\sum_P g_1\!\left(\frac{P}{b}\right)
           e^{iP(y-\ell X_0) + i\ell T P^2/2}\right] \nonumber\\
  &\quad\times
     \left[\frac{2\pi}{Rb}\sum_q g_2\!\left(\frac{q}{b}\right)
           u_q(r)e^{2i\ell T q^2}\right].
  \label{eq:Fb}
\end{align}
Set $F = m^{-1}\sum_b F_b$, and prepare the finite-ring state
\begin{equation}
  \Gamma_0 = (1-\|F\|^2)\sigma_R + |F\rangle\langle F|,
  \label{eq:Gamma-contact}
\end{equation}
which is a valid density matrix once $\|F\|^2<1$.

\emph{Norm, energy, relative entropy, and weighted interval trace.}---In band $b$, the quantization spacing is $\Delta P = 4\pi/R$ and $\Delta q = (2\pi/R)(1+O(R^{-1}b^{-2}))$, so there are $O(Rb)$ active modes in each sum. By mutual orthogonality of the eigenmodes $\phi_{P,q}$ and~\eqref{eq:mode-norm},
\begin{equation}
  \|F_b\|_2^2 = O\!\left((Rb)^{-4}\cdot(Rb)^2\cdot R^2\right) = O(b^{-2}),
  \label{eq:Fb-norm}
\end{equation}
while each mode in band $b$ has energy $E_{P,q} = \frac{1}{2}P^2 + 2q^2 \asymp b^2$, giving $\langle F_b, H_2 F_b\rangle = O(1)$ per band. Because the bands $b=4^j$ have disjoint supports in both $P$ and $q$, the vectors $F_b$ are mutually orthogonal in $L^2(\mathbb{T}_R^2)$ and in the $H_2$-form inner product. Summing over the $m\asymp\log R$ bands yields
\begin{align}
  \|F\|_2^2 &= \frac{1}{m^2}\sum_b \|F_b\|_2^2
            = O\!\left(\frac{1}{m^2 R^{6/5}}\right),
  \nonumber\\
  \langle F, H_2 F\rangle &= \frac{1}{m^2}\sum_b \langle F_b, H_2 F_b\rangle
                          = O\!\left(\frac{1}{m}\right) \longrightarrow 0.
  \label{eq:F-energy}
\end{align}
In particular, $R\|F\|_2^2 = O(m^{-2}R^{-1/5}) = o(1)$. Writing $\rho_F = |F\rangle\langle F|/\|F\|_2^2$ and using convexity of relative entropy together with $S(\rho_F)=0$ and $\log Z_R = O(R)$,
\begin{equation}
\begin{aligned}
 D_R(\Gamma_0)&\le\|F\|_2^2 D_R(\rho_F)\\
 &=\beta\langle F,H_2 F\rangle+\|F\|_2^2(\log Z_R-2\beta\nu)\\
 &=O(m^{-1})+O(R\|F\|_2^2)\to0.
\end{aligned}
  \label{eq:D-contact}
\end{equation}
Under unitary evolution, $\gamma_t = (1-\|F\|_2^2)\sigma_R + |F(t)\rangle\langle F(t)|$ with $F(t)=e^{-itH_2}F$ preserving both $\|F(t)\|_2^2 = \|F\|_2^2$ and $\langle F(t), H_2 F(t)\rangle = \langle F, H_2 F\rangle$. On the two-particle sector, positivity of the kinetic and repulsive contact forms gives $H_{x+J}^{\mathrm{Neu}} \le H_2$ as quadratic forms for every translated interval $x+J$. Hence, uniformly in $x$ and $t$,
\begin{equation}
\begin{aligned}
 &\|\gamma_{t,x+J}-(\sigma_R)_J\|_{1,J}\\
 &\le\|F\|_2^2\!\left[1+\Tr(C_J^2(\sigma_R)_J)\right]+\langle F,H_2 F\rangle\\
 &=O(m^{-1})\to0.
\end{aligned}
  \label{eq:weighted-contact-zero}
\end{equation}

\emph{Initial point contact.}---For the vector $|F(t)\rangle$ in the symmetric $L^2(\mathbb{T}_R^2)$ convention, $\psi(x)^2|F(t)\rangle = \sqrt{2}F(t)(x,x)|0\rangle$, so the extra point contact is $2|F(t)(x,x)|^2$. At $t=0$ and $r=0$, $u_q(0)=1$, so the second bracket in~\eqref{eq:Fb} is bounded uniformly in $b$ by a constant multiple of $\int g_2 = 1$. Applying Poisson summation to the first bracket in~\eqref{eq:Fb} yields $\sum_{n\in\mathbb{Z}} I_{b,n}(x)$, where
\begin{equation}
  I_{b,n}(x) = \int_1^2 g_1(\xi)\exp\!\big(i\phi_{b,n}(\xi)\big)\,d\xi
  \label{eq:poisson}
\end{equation}
with phase $\phi_{b,n}(\xi) = b\xi(x-\ell X_0 - \tfrac{1}{2}nR) + \tfrac{1}{2}\ell T b^2 \xi^2$. Its derivative $\phi'_{b,n}(\xi) = b(x-\ell X_0 - \tfrac{1}{2}nR + \ell T b\xi)$ varies by $\ell T b^2$ across $\xi\in[1,2]$, whereas consecutive periodic images $n$ shift the spatial argument by $R/2$. Because $R\ge\ell^4$ and $b\le R^{7/10}$, one has $\ell b \le R^{19/20} = o(R)$, so at most one image $n_*$ can have a stationary point near $[1,2]$. On that single image, $\phi''_{b,n_*}(\xi) = \ell T b^2$ gives the stationary-phase bound $|I_{b,n_*}(x)| = O_T((b\sqrt{\ell})^{-1})$ (equivalently, the stationary momentum region has width $O_T(\ell^{-1/2})$ inside a band of width $b$). For every $n\neq n_*$, $|\phi'_{b,n}(\xi)|\ge c_0 b R|n-n_*|$ with $|\phi''_{b,n}| = o(bR)$, so repeated integration by parts sums all remaining images to $O((bR)^{-2}) \ll (b\sqrt{\ell})^{-1}$. Consequently $|F_b(0)(x,x)| = O_T((b\sqrt{\ell})^{-1})$ uniformly in $x$, and therefore $\sup_x 2|F(0)(x,x)|^2 \le C_T(\ell R^{6/5})^{-1} \to 0$.

\emph{Focal point contact.}---At $t=\ell T$ and $x_1=x_2=\ell X_0$ (so $y=\ell X_0$, $r=0$), the free-evolution factor $e^{-i\ell T(P^2/2 + 2q^2)}$ cancels both quadratic phases in~\eqref{eq:Fb} identically, $e^{iP(y-\ell X_0)}=1$, and $u_q(0)=1$. Both brackets reduce to Riemann sums of $g_1,g_2$ with mesh $O((Rb)^{-1}) = O(R^{-8/5})$, so each bracket tends to $\int g_1 = \int g_2 = 1$ uniformly over all $b\in[R^{3/5},R^{7/10}]$. Averaging over the $m$ bands gives $F(\ell T)(\ell X_0,\ell X_0)\to 1$, whence the excess point contact at $(\ell X_0,\ell T)$ converges to $2|F(\ell T)(\ell X_0,\ell X_0)|^2 \to 2$, completing the proof.

\end{document}